\documentclass[10pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[a4paper,textwidth=427pt,textheight=731pt,top=57pt,centering]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Tensor factorization and perfect kernels in two-leg profinite comparison},pdfauthor={Lucas Duchet-Annez}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}

\newcommand{\Fix}{\operatorname{Fix}}

\title[Tensor factorization and perfect kernels]{Tensor factorization and perfect kernels in two-leg profinite comparison}
\author{Lucas Duchet-Annez}
\address{ORCID: \href{https://orcid.org/0009-0000-3038-308X}{0009-0000-3038-308X}}
\subjclass[2020]{Primary 11R34, 20E18; Secondary 20C15, 20J06}
\keywords{Profinite groups, Chebotarev density, tensor products, class products, perfect groups}
\begin{document}
\begin{abstract}
Let \(\Pi\) be the Galois group of the maximal extension of \(\Q\) unramified outside a finite set of finite primes. We consider a profinite extension of \(\Pi\times\Pi\) with a diagonal section and compatible pairs of local actions. Suppose that on each irreducible complex representation the local actions are restrictions of a single pair of global representations of \(\Pi\). We prove that the comparison kernel is topologically perfect. In particular the comparison is an isomorphism if its kernel is prosolvable. No splitting of the extension is assumed.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
A two-leg comparison datum is a profinite group \(G\) with maps
\[
 f=(f_1,f_2):G\longrightarrow\Pi^2,\qquad
 \delta:\Pi\longrightarrow G,\qquad
 \lambda_p:G_{\Q_p}^{\,2}\longrightarrow G\quad(p\nmid N),
\]
where \(N\geq1\) is an integer, \(\Pi=\pi_1(\operatorname{Spec}\Z[1/N])\), and geometric points giving the decomposition homomorphisms \(\iota_p:G_{\Q_p}\to\Pi\) are fixed. We require \(f\delta\) to be the diagonal, \(f\lambda_p=\iota_p\times\iota_p\), \(\lambda_p(x,x)=\delta(\iota_p(x))\), and topological generation of \(G\) by \(\delta(\Pi)\) and the chart images. All representations and homomorphisms are continuous. We use arithmetic Frobenius. Chebotarev's theorem shows that the image of \(f\) contains both axes: the closed subgroup of \(\Pi\) generated by the \(\iota_p(G_{\Q_p})\) meets every conjugacy class in every finite quotient, hence equals \(\Pi\).\footnote{A proper subgroup of a finite group cannot meet every conjugacy class. For example, its coset action would then be transitive with every element fixing a coset; the orbit counting formula forbids this.}

\begin{theorem}\label{thm:main}
Assume that for every irreducible finite-dimensional complex representation \(\rho\) of \(G\) there exist two representations \(\rho_1,\rho_2\) of \(\Pi\) such that
\begin{equation}\label{eq:R2}
 \rho\circ\lambda_p \simeq
 (\rho_1\circ\iota_p)\boxtimes(\rho_2\circ\iota_p)
 \qquad\text{for every }p\nmid N.
\end{equation}
The pair may depend on \(\rho\), but not on \(p\). Then \(A=\ker f\) satisfies \(A=\overline{[A,A]}\). In particular, if \(A\) is prosolvable then \(f\) is an isomorphism.
\end{theorem}

The converse to the isomorphism criterion is immediate: irreducible complex representations of \(\Pi^2\) are external tensor products. In \cite{comparison}, the comparison is instead characterized by mixed-prime commutation and a condition on characters; central kernels invisible to characters are classified there. Here higher-dimensional representations supply a new condition and eliminate all abelian chief kernels, including nonsplit ones, without assuming mixed-prime commutation. The proof uses a class-product identity of finite character theory (compare \cite[Lemma~2.2]{GMT}) and Tate's lifting theorem over \(\Q\) as presented by Serre \cite[\S6]{Serre}. No assertion is made that \eqref{eq:R2} follows from automorphic reciprocity, that the charts have a geometric construction, or that a perfect kernel must be trivial.

\section{Character identities and central kernels}

Every finite-dimensional complex representation of a profinite group has finite image: the inverse image of a neighbourhood of the identity in \(\mathrm{GL}_d(\C)\) containing no nontrivial subgroup contains an open subgroup. Under \eqref{eq:R2} the good charts kill inertia in each coordinate, since this is true in every irreducible representation of every finite quotient. Write \(a_p,b_p\) for their two arithmetic Frobenius values, so \(a_pb_p=b_pa_p=\delta(x_p)\), where \(x_p=\iota_p(\mathrm{Frob}_p)\).

For all integers \(i,j\) the trace identity for any irreducible character \(\chi\) of a finite quotient \(H\) is
\[
 \chi(1)\chi(a_p^ib_p^j)=\chi(a_p^i)\chi(b_p^j).
\]
A normalized class sum acts on the \(\chi\)-representation as its character value divided by \(\chi(1)\). Thus the normalized class sums of \(a_p^i,b_p^j\) multiply to that of \(a_p^ib_p^j\); comparing their supports gives
\begin{equation}\label{eq:class}
 (a_p^i)^H(b_p^j)^H=(a_p^ib_p^j)^H.
\end{equation}
Here \(h^H\) denotes the conjugacy class of \(h\). The identity applies also to powers in the associated procyclic subgroups, by reduction to integer exponents in \(H\).

Two other consequences will be used. For any \(\rho\) as in \eqref{eq:R2},
\begin{equation}\label{eq:diag}
 \rho\delta\simeq\rho_1\otimes\rho_2
\end{equation}
by equality of characters on good Frobenius classes in a finite quotient recording all three representations and by Chebotarev. For one-dimensional \(\rho\), the corresponding characters of \(G\) agree on the diagonal and both charts, hence agree on \(G\). In particular every character kills \(A\).

\begin{lemma}\label{lem:central}
If \(A\) is central, \eqref{eq:R2} implies \(A=1\).
\end{lemma}
\begin{proof}
We recall the restricted-ramification form of Tate's vanishing,
\(H^2(\Pi,\Q/\Z)=0\) with trivial action, used in \cite[Lemma~3.1]{comparison}. To see the ramification point, lift an extension by finite cyclic scalars to \(G_{\Q}\) using Tate's theorem \cite[\S6]{Serre}, allowing a finite enlargement of the scalar group. At \(p\nmid N\) a lift obtained from the unramified procyclic quotient differs on the local Galois group by a character, so the lift's restriction to inertia is a character of \(\Z_p^\times\) by local class field theory. Only finitely many such inertia characters are nontrivial. The global cyclotomic character gives a twist with the inverse of each such component and no others; the twisted lift factors through \(\Pi\). Consequently a finite-image character of a central kernel extends across an extension of \(\Pi\): push the extension out by that character into \(\Q/\Z\), split, and project to the scalars.

Put \(N_1=f^{-1}(\Pi\times1)\), \(N_2=f^{-1}(1\times\Pi)\). They generate \(G=N_1N_2\) and meet in \(A\). Mixed commutators determine a continuous alternating bicharacter \(z:\Pi^{\mathrm{ab}}\times\Pi^{\mathrm{ab}}\to A\), with convention \(yx=xy\,z(f_1(x),f_2(y))\) for \(x\in N_1,y\in N_2\). The bicharacter is independent of lifts by centrality, and it is alternating by the same-prime charts and Chebotarev in finite abelian quotients. Suppose \(z\ne1\). Choose a finite-image character \(\omega\) of \(A\) for which \(\kappa=\omega z\ne1\); it factors in both variables through a common finite abelian quotient \(M\) of \(\Pi\). Extend \(\omega\) to characters \(\eta_i\) of \(N_i\).

Choose an irreducible projective representation of \(M\) with scalar commutator \(\kappa(u,v)\) in the convention \(S(v)S(u)=\kappa(u,v)S(u)S(v)\). For completeness, a finite-valued cocycle with this commutator is obtained by multiplying the strictly triangular entries of the alternating pairing in cyclic coordinates; an irreducible module of its complex twisted group algebra gives the projective representation. Inflate to \(\Pi\) and linearize by Tate's vanishing. Write \(\sigma\) for the resulting irreducible representation of \(\Pi\). Its commutator is unchanged by the scalar correction. The formula
\[
 \rho(xy)=\eta_1(x)\eta_2(y)\sigma(f_1(x))\sigma(f_2(y))
 \qquad(x\in N_1,\ y\in N_2)
\]
is independent of the presentation since \(\eta_1|_A=\eta_2|_A\), and multiplicative by the scalar commutator relation. It is continuous by the compact quotient map \(N_1\times N_2\to G\), and irreducible since the image of \(N_1\) acts as \(\sigma(\Pi)\) up to scalars. Pick \(u\) off the radical of \(\kappa\) and \(p\) with \(x_p\) mapping to \(u\). Conjugation by \(\sigma(v)\), for a suitable lift of \(v\in M\), gives \(\operatorname{tr}\sigma(x_p)=0\). Hence \(\operatorname{tr}\rho(a_p)=0\), whereas \(\rho(a_pb_p^{-1})\) is an invertible scalar and has nonzero trace. This contradicts the rank-one trace identity. Therefore \(N_1,N_2\) commute.

If \(A\ne1\), extend a nontrivial character \(\omega\) of \(A\) to both \(N_i\) as above. Then \(xy\mapsto\eta_1(x)\eta_2(y)\) is a character of \(G\) nontrivial on \(A\), a contradiction.
\end{proof}

\section{Finite abelian chief kernels}

It suffices to rule out a nonzero abelian kernel. Indeed the quotient by \(\overline{[A,A]}\) retains all hypotheses, since the representation condition passes to quotients over \(\Pi^2\). If an abelian \(A\) is nonzero, choose an open normal subgroup of \(G\) meeting \(A\) properly. Above its intersection with \(A\) take a maximal proper \(G\)-normal subgroup of \(A\) and divide by it. The resulting \(A\) is finite and an irreducible \(\F_\ell\)-module for \(\Pi^2\), with nontrivial action by Lemma~\ref{lem:central}. Let \(L_i\) denote the finite image of the \(i\)-th axis on \(A\). A simple module for a finite direct product becomes, after extending scalars to a finite splitting field, a direct sum of simple external tensors; indeed the two group algebras have commuting actions and the simple modules of the tensor product are the simple modules of the tensor product of their semisimple quotients. One may choose any absolutely simple constituent: over a finite base field the constituents are field conjugate. Fixed-space inclusions can be checked after scalar extension.

\subsection{A common-prime restriction}

\begin{lemma}\label{lem:orders}
The integer \(\gcd(|L_1|,|L_2|)\) is a power of \(\ell\).
\end{lemma}
\begin{proof}
Choose a common finite quotient \(Q\) of \(\Pi\) recording the two axis actions. If \(x\in Q\) has order prime to \(\ell\), choose \(p\) with \(x_p\) conjugate to \(x\), and transport the chart by the diagonal to use \(x\) itself. Take the powers of \(a_p,b_p\) given by the idempotent of \(\widehat{\Z}\) whose \(\ell\)-component is zero and whose other components are one. They have unaffected actions on \(A\); in finite quotients their orders are prime to \(\ell\). Write \(u,v\) for any further integer powers of these two elements and \(U,V\) for their actions on \(A\). Take a finite quotient \(H\) retaining \(A\). For \(t\in A\), \eqref{eq:class} makes \((tut^{-1})v\) conjugate to \(uv\). In additive notation this is a translate of \(uv\) by \((1-U)t\). A translate \(yuv\) conjugate to \(uv\) has the same order, prime to \(\ell\); the cyclic norm therefore kills \(y\), so \(y\in(1-UV)A\). Interchanging \(u\) and \(v\) yields
\[
 (1-U)A+(1-V)A=(1-UV)A,
\]
where the other containment follows from commutation. On the dual, this says \(\Fix(UV)=\Fix(U)\cap\Fix(V)\).

If a prime \(r\ne\ell\) divides both image orders, a Sylow \(r\)-subgroup of \(Q\) maps onto Sylow \(r\)-subgroups in both images. The union of the two proper kernels does not exhaust that Sylow subgroup. Thus there is an \(r\)-element \(x\) with both images nontrivial. Take powers of its axis actions of order \(r\). On a simple external tensor constituent of the dual, one may take nontrivial eigenvalues \(\alpha,\beta\) of the two operators, and change the power on the second axis to get \(\alpha\beta=1\). Their eigenvector tensor violates the fixed-space identity.
\end{proof}

\subsection{A compatible split extension}

\begin{lemma}\label{lem:split}
If \(f\) has a homomorphic section \(s\) with \(s\circ\operatorname{diag}=\delta\), the nonzero finite abelian chief kernel above is impossible.
\end{lemma}
\begin{proof}
Write the split coordinates as \(A\rtimes\Pi^2\) and pass to the finite quotient \(H=A\rtimes Q^2\) recording both axis actions. For a chart based at \(x\in Q\), let \(X,Y\) be the actions of \((x,1),(1,x)\) on \(A\). Here \(a_pb_p=(0,x,x)\). The translations of conjugates of \((0,x,x)\) with projection \((x,x)\) are exactly \((1-XY)A\). The proof of Lemma~\ref{lem:orders} thus gives the same fixed-space identity for \(a_p,b_p\), without any restriction on the order. If \(\ell\) divides both image orders, the same Sylow argument produces an \(x\) with nontrivial unipotent axis actions. On an external tensor constituent of the dual choose two length-two strings \(Xe=e+e_1,\ Xe_1=e_1\) and \(Yv=v+v_1,\ Yv_1=v_1\) on separate factors. The tensor \(e_1\otimes v-e\otimes v_1\) is fixed by \(XY\) but not by \(X\). This contradicts the identity. Hence \(|L_1|\) and \(|L_2|\) are coprime.

For any given chart write \(a_p=(-w,x,1)\), \(b_p=(w,1,x)\) in \(H\), with \(w\in A^X\cap A^Y\). Indeed their product is the pure section and commutation forces their translation parts to be fixed by \(XY\), hence separately by \(X,Y\) using coprimality. Upon interchanging the axes if necessary let \(L=\operatorname{ord}(X)\) be prime to \(\ell\). For an orbit \(\mathcal O\) of \(Q^2\) on the complex character group \(\widehat A\), induce from the extension of one weight to its stabilizer which is trivial on the section coordinate. This is irreducible: restriction to \(A\) has one-dimensional distinct weight spaces and the full group permutes them transitively. Its character on \(a_p^{Lk}b_p^j\) is
\[
 \sum_{\substack{\tau\in\mathcal O\\Y^j\tau=\tau}}
        \tau(w)^{j-Lk}.
\]
The rank-one trace identity and linear independence of the characters \(k\mapsto\sigma^{-Lk}\) for \(\ell\)-th roots \(\sigma\) show that
\[
 \sigma^j\#\{\tau\in\mathcal O:Y^j\tau=\tau,\ \tau(w)=\sigma\}
  =c_j\#\{\tau\in\mathcal O:\tau(w)=\sigma\}
\]
with the same \(c_j\) for all \(\sigma\). Take \(j\) equal to the prime-to-\(\ell\) part of the order of \(Y\). The unipotent \(Y^j\) on \(\widehat A\), regarded as an \(\F_\ell\)-space, fixes a nonzero weight. Use its orbit \(\mathcal O\); some count on the left is nonzero, so \(c_j\ne0\). For each \(\sigma\) occurring on the right the positive counts give the same complex phase \(\sigma^j\). It follows that \(\tau(w)\) is constant on \(\mathcal O\). Differences of weights in a nonzero orbit span \(\widehat A\): the span is a nonzero invariant subspace, since the irreducible action is nontrivial. Thus \(w=0\). This works at every chart and detects the actual translation in \(G\), because the finite split quotient retains \(A\). All the charts then lie in the section, contradicting generation.
\end{proof}

\section{Both axes acting in the nonsplit case}

Assume that both \(L_1,L_2\) are nontrivial. We first construct a finite extension \(H\) by \(A\) over \(P_1\times P_2\) from which \(G\) is obtained by pullback, with each kernel \(P_i\to L_i\) an elementary abelian \(\ell\)-group.

Choose an open normal \(K\) of \(G\) disjoint from \(A\) and \(B_1\times B_2\subset f(K)\) with the \(B_i\) open normal in \(\Pi\). Quotienting by \(K\cap f^{-1}(B_1\times B_2)\) gives a finite extension \(H_0\) over \(Q_1\times Q_2\), \(Q_i=\Pi/B_i\), and retains \(A\). Since \(K\) centralizes \(A\), the maps \(Q_i\to L_i\) exist. Write \(R_i\subset H_0\) for the inverse image of \(\ker(Q_i\to L_i)\) on that axis. It centralizes \(A\). Every element over the opposite axis acts on any \(r\in R_i\) by replacing it by \(ra\) for some \(a\in A\). Such conjugations fix
\[
 M_i=[R_i,R_i]R_i^\ell
\]
pointwise, with \(R_i^\ell\) the subgroup generated by \(\ell\)-th powers. Since the opposite axis has no invariants in \(A\), \(M_i\cap A=1\). The \(M_i\) are normal and their base images lie on distinct axes, so \(M_1M_2\cap A=1\). Set \(H=H_0/(M_1M_2)\) and \(P_i=Q_i/f_i(M_i)\), using the projections from \(H_0\). This has the required elementary abelian kernels. The pullback claim follows directly because \(G\to H\) induces the identity on \(A\): in a fibre of the map to the base, the \(H\)-coordinate can be corrected by an element of \(A\), uniquely.

Let \(D:\Pi\to H\) be the projected diagonal. Choose an irreducible representation \(\rho\) of \(H\) nontrivial on \(A\), using the regular representation. It is faithful on \(A\) by irreducibility of the module \(A\). In addition to \eqref{eq:diag}, the two chart restrictions give
\begin{equation}\label{eq:axis}
 \rho_i(x)^\ell=1\qquad\text{if }x\text{ maps to }1\text{ in }P_i.
\end{equation}
Indeed in any common finite quotient of \(\Pi\) recording all representations and projections, Chebotarev represents the class of \(x\) by \(x_p\). The \(i\)-th axis chart at this prime maps to \(A\subset H\) and has exponent dividing \(\ell\), proving \eqref{eq:axis}.

Let \(U_i\) be the normal subgroup of \(P_i\) generated by its prime-to-\(\ell\) elements. Let \(X_1\) be the subgroup of \(\Pi\) mapping into \(U_1\times1\) and killed by \(\rho_2\), and let \(X_2\) be its counterpart. These are normal in \(\Pi\) and map onto \(U_i\). For example, lift a prime-to-\(\ell\) element \(u\in P_1\) to the common finite quotient just used. Raise the lift to a power divisible by \(|P_2|\) and by the \(\ell\)-part of its own order, and congruent to one modulo \(\operatorname{ord}(u)\). The Chinese remainder theorem applies by Lemma~\ref{lem:orders} and the construction of \(P_i\). The result projects to \((u,1)\), has order prime to \(\ell\), and is killed by \(\rho_2\) by \eqref{eq:axis}. Taking products proves the assertion.

For \(x_i\in X_i\), the elements \(D(x_i)\) commute by \eqref{eq:diag}: their commutator is in \(A\) and killed by \(\rho\). Moreover \(A^{U_i}=0\); this invariant space is stable under \(P_1\times P_2\), and if it were all of \(A\) the \(i\)-th axis would act through an \(\ell\)-group, which has nonzero fixed vectors and thus acts trivially by normality and irreducibility. It follows that \(D(X_i)\cap A=1\), since this intersection centralizes the image of the other \(X_j\). Hence \(J=D(X_1)D(X_2)\) maps isomorphically onto \(U_1\times U_2\).

All complements to \(A\) over \(U_1\times U_2\) are \(A\)-conjugate. To prove this, identify the preimage with the semidirect product via \(J\). A complement is the graph of a cocycle with restrictions \(h,k\) to \(U_1,U_2\) satisfying
\[
 (v-1)h(u)=(u-1)k(v).
\]
Thus \([h]\in H^1(U_1,A)\) is fixed by \(U_2\). The restriction of \(A\) to \(U_2\) is semisimple: the translates of any simple \(U_2\)-submodule span \(A\) by normality and irreducibility, making it a sum of simple modules. It has no trivial constituent. Since \(U_2\) centralizes \(U_1\), the cohomology group is a \(U_2\)-subquotient of a direct sum of copies of \(A\). Therefore \([h]=0\). Subtract a coboundary to kill \(h\); then \(k\) takes values in \(A^{U_1}=0\). This proves the conjugacy assertion.

As \(U_1\times U_2\) is normal, \(H=A\,N_H(J)\). Its intersection \(A\cap N_H(J)\) is trivial: an element of \(A\) normalizing \(J\) centralizes \(J\), so lies in \(A^{U_1\times U_2}=0\). Therefore \(N_H(J)\) is a complement over \(P_1\times P_2\). It contains \(D(\Pi)\) because \(X_1,X_2\) are normal. This gives a section of \(f\) compatible with \(\delta\) by the pullback description, contradicting Lemma~\ref{lem:split}.

\section{Only one axis acting}

Suppose that the first axis acts nontrivially and the second trivially. Use the splitting \(G=N_2\rtimes\delta(\Pi)\) of \(f_1\), keeping \(N_i\) as in Lemma~\ref{lem:central}. Then \(N_2\) centralizes \(A\) and conjugation by \(N_1\) fixes \([N_2,N_2]N_2^\ell\) pointwise, by the same argument with central translates used above. The closure of that subgroup is disjoint from \(A\), so the maximal elementary abelian profinite quotient of \(N_2\) retains \(A\). Pass to a finite \(\Pi\)-stable quotient \(C_0\) retaining \(A\); this is possible by taking an open subgroup disjoint from \(A\) and intersecting its finitely many \(\Pi\)-translates (the stabilizer of an open subgroup is open by compactness). The action on \(C_0/A\) is trivial because \(\delta\) acts by inner automorphisms on \(N_2/A\simeq\Pi\). Divide \(C_0\) by \(C_0^\Pi\), which is disjoint from \(A\), to get \(C\). This creates no new invariants: a difference of a lift with its translate lies in \(A\) and would have to lie in \(C_0^\Pi\). We have \(A\subset C\), \(C^\Pi=0\), and the trivial \(\Pi\)-module \(T=C/A\). The map to \(T\) factors as \(N_2\to \Pi\xrightarrow{\eta}T\) through \(f_2\). Take a finite quotient \(Q\) of \(\Pi\) recording the action on \(C\) and \(\eta\). Thus \(G\) surjects onto \(H=C\rtimes Q\) and \(\delta\) maps to the pure section.

At a chart write \(x\) for the Frobenius image in \(Q\) and \(b\in C\) for the second Frobenius image, so \(b\bmod A=\eta(x)\), \(xb=b\), and the product of the chart images is \((0,x)\). Replacing \(b\) by \(qb\) in the class product \eqref{eq:class} gives a conjugate of \((0,x)\) with translation \(x(qb-b)\). Hence \((q-1)b\in(1-x)C\) for all \(q\in Q\). If \(b\ne0\), the span of the differences \((q-1)b\) is a nonzero invariant subspace of \(A\) and equals \(A\). In particular Chebotarev yields, for all \(x\in Q\),
\begin{equation}\label{eq:eta}
 \eta(x)\ne0\quad\Longrightarrow\quad (1-x)C=A.
\end{equation}
If \(T=0\), any nonzero chart value \(b\) would imply \((1-x)A=A\) and \(xb=b\), a contradiction. Then all charts and the diagonal map into the pure section, contradicting generation of \(H\).

If \(T\ne0\), take a Sylow \(\ell\)-subgroup of \(Q\) and a nonzero fixed weight \(\omega\in A^*\) for this subgroup. Its stabilizer \(S\subset Q\) has index prime to \(\ell\), and \(\eta(S)=T\). For \(s\in S\) let \(\psi(s)\in T^*\) be the functional given by \(\psi(s)(c\bmod A)=\omega((s-1)c)\). The formula is well-defined and additive in \(s\) because \(\omega\) is \(S\)-invariant. By \eqref{eq:eta}, \(\ker\psi\subset\ker(\eta|_S)\). Hence there is a linear map \(B:T^*\to T\) with \(B\psi=\eta|_S\), extending the map on the image of \(\psi\).

Extend \(\omega\) to a linear functional \(\lambda\) on \(C\) and set \(\Lambda=\sum_r r\lambda\) for representatives \(r\) of the left cosets \(Q/S\). Its restriction to \(A\) is an invariant linear functional, hence zero. Thus \(\Lambda\in T^*\) is fixed by \(Q\). For \(g\in Q\), write \(gr=r's_r\), with \(r'\) the permuted representative. One has \(s_r\lambda-\lambda=-\psi(s_r)\) under the dual action. Thus \(g\Lambda-\Lambda=-\sum_r\psi(s_r)=0\). Applying \(B\), and using \(\eta(s_r)=\eta(g)+\eta(r)-\eta(r')\), gives
\[
 0=\sum_r\eta(s_r)=[Q:S]\eta(g).
\]
This contradicts surjectivity of \(\eta\) onto the nonzero \(\F_\ell\)-space \(T\).

The two cases exclude the nonzero abelian chief kernel. Hence \(A/\overline{[A,A]}=1\) as asserted in Theorem~\ref{thm:main}. A nontrivial prosolvable group has a nontrivial finite solvable quotient and thus a nontrivial abelian quotient; this proves the last assertion. \qed

\end{document}